\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[a4paper,textwidth=152mm,hcentering,top=26mm,bottom=28mm,headsep=6mm]{geometry}
\usepackage{microtype}
\AtBeginDocument{\begingroup\footnotesize\fontencoding{OT1}\selectfont\endgroup}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Infinite-dimensional common subspaces of Lp and Lr for p < 2 < r},pdfsubject={Isometric embeddings of Banach spaces}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\K}{\mathbb K}
\newcommand{\E}{\mathbb E}
\newcommand{\M}{\mathcal M}
\newcommand{\eps}{\varepsilon}
\newcommand{\fall}[2]{#1^{\underline{#2}}}
\DeclareMathOperator{\Beta}{Beta}
\title[Common isometric subspaces of $L_p$ and $L_r$]
{Infinite-dimensional common subspaces\\
of $L_p$ and $L_r$ for $p<2<r$}

\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{12 December 2026}

\begin{document}
\begin{abstract}
For every $1\le p<2<r<\infty$ we give an equivalent norm on $\ell_2$
which fails the parallelogram identity and for which the space embeds
linearly and isometrically into both $L_p$ and $L_r$. The norm agrees
with the Hilbert norm on a hyperplane and can be chosen arbitrarily
close to it on the unit sphere. This answers a question of Albiac and
Kalton over both scalar fields.
\end{abstract}
\maketitle

\section{Introduction}

A Banach space isomorphic to a subspace of both $L_p$ and $L_r$,
where $1\le p<2<r<\infty$, is isomorphic to a Hilbert space
\cite[Corollary~7.1.4(b)]{ak}. Albiac and Kalton
\cite[Problem~7.1.5]{ak} asked whether, in infinite dimensions,
a space isometric to a closed subspace of each of $L_p$ and $L_r$
must be isometric to a Hilbert space. See also \cite[p.~75]{kk}. Koldobsky \cite{kol} gave finite-dimensional
counterexamples. We give a negative answer for every pair $p,r$.

Let $\K=\R$ or $\C$, $L_q=L_q((0,1);\K)$ and
$H=\K\oplus_2\ell_2(\K)$. For $0<\theta<1$ and $\eps>0$ put
\begin{equation}\label{eq:norm}
 N_{\theta,\eps}(a,h)=
 (\|h\|_2^2+|a|^2)^{(1-\theta)/2}
 (\|h\|_2^2+(1+\eps)|a|^2)^{\theta/2}.
\end{equation}

\begin{theorem}\label{thm:main}
Let $1\le p<2<r<\infty$ and put $m=r/2$. If $m$ is an integer,
take $\theta=1/m$. Otherwise fix $\lfloor m\rfloor/m<\theta<1$.
There exists $\eps_0>0$ such that, for $0<\eps\le\eps_0$,
$N_{\theta,\eps}$ is a norm on $H$ and $(H,N_{\theta,\eps})$ is
linearly isometric to a closed subspace of each of $L_p$ and $L_r$.
For $p=3/2$ and $r=4$ one may take $\theta=1/2$ and $\eps_0=1$.
\end{theorem}

By \eqref{eq:norm}, $N=N_{\theta,\eps}$ agrees with $\|\cdot\|_H$
on $\{0\}\oplus\ell_2$ and satisfies
$\|\cdot\|_H\le N\le(1+\eps)^{\theta/2}\|\cdot\|_H$.
Thus whenever $N$ is a norm it is complete. For $e=(1,0)$ and $f=(0,e_1)$,
strict concavity gives
\[
 N(e\pm f)^2=2(1+\eps/2)^\theta
 >1+(1+\eps)^\theta=N(e)^2+N(f)^2.
\]
Thus the parallelogram identity fails. By the Mazur--Ulam theorem
this also rules out a metric isometry onto a Hilbert space.

For a short solution of the original problem we take real $L_1$
and $L_4$. We apply Lonke's criterion for rotationally symmetric
norms \cite{lonke} and the Gaussian representation of Ryabogin and
Zvavitch \cite{rz} to the profile of $N_{1/2,1}$. For general $p,r$ we keep the Gaussian embedding
on the hyperplane fixed and change the law of a single coordinate.

Let $G_1,G_2,\ldots$ be independent copies of a standard Gaussian
$G$ in $\K$, viewed as $\R^d$ with $d=\dim_{\R}\K$. Set
$S(h)=\sum_{j\ge1}h_jG_j$. Since multiplication by $b\in\K$ scales
the covariance of $G$ by $|b|^2$, the series converges in every
$L_q$, $1\le q<\infty$, and has the law of $\|h\|_2G$. All random
variables below may be realized on $(0,1)$.

\section{A real example}

\begin{proposition}
Over $\R$, $(H,N_{1/2,1})$ embeds isometrically into $L_1$ and $L_4$.
\end{proposition}

\begin{proof}
Take $Z$ independent of the $G_j$ with probabilities $3/16,5/8,3/16$
at $-2,0,2$, respectively. Since $\E Z^2=3/2$ and $\E Z^4=6$,
\[
 \tfrac13\E|S(h)+aZ|^4
 =(\|h\|_2^2+a^2)(\|h\|_2^2+2a^2)=N_{1/2,1}(a,h)^4.
\]
This gives the $L_4$ embedding. For $L_1$ we use the profile
\[
 \psi(t)=N_{1/2,1}(t,e_1)=[(1+t^2)(1+2t^2)]^{1/4}.
\]
By \cite[Theorem~2.4]{lonke} it suffices to show that
$u\mapsto\psi''(\sqrt u)$ is completely monotone on $[0,\infty)$.
Indeed, the plane norm is smooth off the origin and the normalized
sign-symmetric basis $f,2^{-1/4}e$ merely rescales the argument
of $\psi$ by $2^{-1/4}$.

With $z=(1+u)^{-1}$, differentiation gives
\[
 \psi''(\sqrt u)=\frac{3z^{3/2}}{2^{15/4}}F(z),\qquad
 F(z)=(4-3z+z^2)(1-z/2)^{-7/4}.
\]
All Taylor coefficients of $F$ at zero are nonnegative, since
$F(0)=4$ and
\[
 8F'(z)=(4+5z)(1-z/2)^{-11/4}+2z(1-z/2)^{-7/4}.
\]
Thus $\psi''(\sqrt u)$ is a positive sum of the completely monotone
functions $(1+u)^{-n-3/2}$, $n\ge0$. The Taylor series of $F$ has
radius $2$ and may be differentiated termwise.

To obtain the isometry explicitly, note that $\psi$ is even, smooth
and convex, with
$\psi(t)-t\psi'(t)=(2+3t^2)/(2\psi(t)^3)\to0$ as $t\to\infty$.
By \cite[Lemma~4.1, (21)]{rz} and homogeneity there is a finite
positive measure $\eta$ such that
\[
 N_{1/2,1}(a,h)=\int_{(0,\infty)}
     \E\big|a+(2\lambda)^{-1/2}S(h)\big|\,d\eta(\lambda).
\]
The case $h=0$ follows by continuity. If $M=\eta((0,\infty))$ and
$\Lambda$ has law $\eta/M$ independently of the $G_j$, the desired
map is $(a,h)\mapsto M(a+(2\Lambda)^{-1/2}S(h))$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}

For $q=p,r$ put $\alpha=q/2$, $\beta=\theta\alpha$ and $c_q=\E|G|^q$.
It suffices to find a probability density $\rho$ on $\K$ such that,
for $s\ge0$ and $x=s+1$,
\begin{equation}\label{eq:target}
 (\M_q\rho)(s):=c_q^{-1}\int_{\K}\E|z+\sqrt{s}\,G|^q\rho(z)\,dz
 =x^{\alpha-\beta}(x+\eps)^\beta.
\end{equation}
Indeed, take $Z$ of density $\rho$ independent of the $G_j$ and set
$T(a,h)=c_q^{-1/q}(aZ+S(h))$. For $a\ne0$, rotation invariance gives
\[
 \|T(a,h)\|_q^q=|a|^q(\M_q\rho)(\|h\|_2^2/|a|^2)
 =N_{\theta,\eps}(a,h)^q.
\]
For $a=0$ both norms equal $\|h\|_2$. Thus $N_{\theta,\eps}$ is
a norm and both ranges are closed.

We also apply $\M_q$ to signed densities integrable against
$1+|z|^q$. Write $g_v(z)=(2\pi v)^{-d/2}\exp(-|z|^2/(2v))$,
$g_v^{(j)}=\partial_v^j g_v$, and
$\fall{b}{j}=\prod_{i=0}^{j-1}(b-i)$. Adding independent Gaussians
and differentiating in $v$ gives
\begin{equation}\label{eq:gauss}
 (\M_q g_v^{(j)})(s)=\fall{\alpha}{j}(s+v)^{\alpha-j},
 \qquad \int_{\K}g_v^{(j)}(z)\,dz=0\quad(j\ge1).
\end{equation}
The first identity holds also for $j=0$. By induction
$g_v^{(j)}=v^{-j}g_vP_j(|z|^2/(2v))$ for a monic polynomial $P_j$
of degree $j$. For $1\le v\le2$ this gives a polynomial times a
Gaussian as a common integrable majorant, also with weight $1+|z|^q$,
justifying differentiation and Fubini's theorem below. Moreover,
$g_v^{(j)}\ge-C_jg_1$ uniformly on this interval, since it is
nonnegative outside a fixed ball and $g_v^{(j)}/g_1$ is bounded
on the ball.

If $q=r$ and $m$ is an integer, then $\beta=1$ and
\eqref{eq:gauss} gives \eqref{eq:target} with the density
\[
 \rho=g_1+\frac{\eps}{m}g_1^{(1)}
 =g_1\left(1+\frac{\eps}{2m}(|z|^2-d)\right)
 \qquad(0<\eps\le1).
\]

In all other cases $k=\lceil\alpha\rceil$ satisfies
$k-1<\beta<\alpha<k$. We use the elementary identity
\begin{equation}\label{eq:beta}
 \E(x+tU)^{-A-B}=x^{-B}(x+t)^{-A},\qquad U\sim\Beta(A,B),
\end{equation}
valid for $A,B,x>0$ and $t\ge0$ by the substitution
$w=u(x+t)/(x+tu)$ in the beta integral.
Take $U\sim\Beta(k-\beta,1-\alpha+\beta)$ and put
$b_j=\fall{\beta}{j}/\fall{\alpha}{j}$ for $0\le j\le k$. Define
\[
 \rho=\sum_{j=0}^{k-1}b_j\frac{\eps^j}{j!}g_1^{(j)}
 +b_k\int_0^\eps\frac{(\eps-t)^{k-1}}{(k-1)!}
 \E\left[g_{1+tU}^{(k)}+\frac{tU}{k-\alpha}g_{1+tU}^{(k+1)}\right]dt .
\]
By \eqref{eq:gauss} and \eqref{eq:beta}, applying $\M_q$ to $b_k$
times the expectation gives
\[
 \fall{\beta}{k}x\,\E(x+tU)^{\alpha-k-1}
 =\frac{d^k}{dt^k}\big[x^{\alpha-\beta}(x+t)^\beta\big].
\]
The sum transforms into the Taylor polynomial at zero evaluated at
$\eps$, proving \eqref{eq:target} by Taylor's formula with integral
remainder. The term $g_1$ has mass one. Since $b_j>0$ and $k>\alpha$,
the remaining terms are mixtures of derivatives of mass zero with
nonnegative weights of total size $O(\eps)$. Hence $\rho\ge(1-C\eps)g_1$ for
$0<\eps\le1$. This proves the assertion for sufficiently small $\eps$.

It remains to allow $0<\eps\le1$ when $q=3/2$ and $\theta=1/2$.
Put $V=1+\eps U$ with $U\sim\Beta(5/8,5/8)$, $Y=s+V$,
$D=x(x+\eps)$ and $Q(v)=(v-1)(1+\eps-v)$. By \eqref{eq:beta},
\begin{align*}
 D^{3/8}=D\,\E Y^{-5/4}
 &=\E\big[(Y^2+Q'(V)Y-Q(V))Y^{-5/4}\big]\\
 &=\E\big[Y^{3/4}-\tfrac35 Q(V)Y^{-5/4}\big].
\end{align*}
For the last equality integrate the derivative of
$Q(v)^{5/8}(s+v)^{-1/4}$ from $1$ to $1+\eps$ and use that $V$
has density proportional to $Q^{-3/8}$. By \eqref{eq:gauss} we may
therefore take $\rho=\E[g_V+\tfrac{16}{5}Q(V)g_V^{(2)}]$.
Indeed, $8Q(v)\le8(v-1)(2-v)\le v^2$ on this interval and
\[
 \frac{4v^2g_v^{(2)}(z)}{g_v(z)}
 =(|z|^2/v-d-2)^2-2(d+2)\ge-8.
\]
Thus the integrand is at least $g_V/5$, as required.\qed

\section*{Acknowledgments}

The original draft was generated exclusively by GPT-Astra 6.3
in response to a request to solve Problem~7.1.5 of \cite{ak}.
The manuscript has so far undergone almost no human revision, and
the arguments have not been subjected to systematic independent
verification.

\end{document}